\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=0.98in,vmargin=0.92in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A bound for cliques in prime Paley graphs}}
\newtheorem*{theorem}{Theorem}
\newtheorem*{lemma}{Grid lemma}
\newcommand{\F}{\mathbb F_p}
\newcommand{\V}{\mathcal V}
\newcommand{\Lcal}{\mathcal L}
\newcommand{\xx}{\mathbf x}
\newcommand{\yy}{\mathbf y}
\newcommand{\UU}{\mathbf U}
\newcommand{\ii}{\mathbf i}
\newcommand{\al}{{\boldsymbol\alpha}}
\newcommand{\be}{{\boldsymbol\beta}}
\newcommand{\step}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\DeclareMathOperator{\spn}{span}
\begin{document}
\setlength{\abovedisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\begin{center}
{\Large\bfseries A $p^{1/3+o(1)}$ bound for cliques in prime Paley graphs}
\end{center}
\begin{abstract}
We prove that the clique number of the Paley graph of prime order $p$ is at most $p^{1/3+o(1)}$. The proof extends a recent argument communicated by Cochrane to a natural limit. The main step is a high-dimensional grid lemma proved by induction on the dimension. We then note that one can use Brunn--Minkowski to make the error term explicit.
\end{abstract}

For a prime $p\equiv1\pmod4$, two vertices of the Paley graph $G_p$ on $\F$ are adjacent if their difference is a nonzero square.

\begin{theorem}
For every fixed integer $d\ge2$, we have $\omega(G_p)\ll_d p^{d/(3d-1)}$. In particular,
\[
                         \omega(G_p)\le p^{1/3+o(1)}.
\]
\end{theorem}

The case $d=2$ is the bound $O(p^{2/5})$ obtained by Cochrane in \cite{C}. Following the argument from \cite{C}, we construct a rational function agreeing with a polynomial on a grid. Differentiation produces distinct pole orders, yet the restrictions still have small degree. We rule this out by passing from $k$ variables to $k-1$ in the grid lemma below.

\section*{1. Proof of the theorem}
Put $t=(p-1)/2$ and $K=\F(T)$. For positive integers $e,J$ and independent variables $U_i$, let
\[
 W_j=[Z^j]\prod_{i=1}^d(U_i+Z)^{-t},\qquad
 \V(e,J)=\spn_K\{\UU^\ii W_j:0\le i_1,\ldots,i_d<e,\ 0\le j<J\}.
\]
We use standard multi-index notation, with $|\ii|=\sum_r i_r$. For $B\subseteq\F$ of size $n$, evaluation means substituting $U_i=T-u_i$ for all $(u_1,\ldots,u_d)\in B^d$, keeping $T$ indeterminate.

\begin{lemma}
Suppose $d$ is fixed, $n\to\infty$, $e=o(n)$, $e=o(J)$, $J=o(p)$ and $Je^{d-1}=o(n^d)$. Then
\[
 \dim_K\V(e,J)\ll_d Je^{d-1},\qquad
 \dim_K\ker\big(\V(e,J)\longrightarrow K^{B^d}\big)=o(Je^{d-1}).
\]
\end{lemma}

\begin{proof}[Proof of the theorem assuming the lemma]
If the bound for some fixed $d$ fails, there is a sequence of cliques containing disjoint sets $A,B$ of size $n$ with $p=o(n^{3-1/d})$. Set
\[
          e=\lfloor n^{1-1/d}\rfloor,\qquad J=\lceil\sqrt{pe}\rceil.
\]
Since $e=o(p)$ and $p=o(n^2e)$, we have $e=o(J)$, $J=o(p)$, $p=o(nJ)$ and $J=o(ne)$. Thus $Je^{d-1}=o(ne^d)=o(n^d)$, and the lemma applies even with $e,J$ doubled.

\step{An identity on the grid.}
Let $D_A=\prod_{a\in A}(T-a)^J$ and $z=T-T^p$. On the grid,
\begin{equation}\label{local}
                         \sum_{j<J}(-z)^j W_j\equiv1\pmod{D_A} .
\end{equation}
Indeed, $z\equiv T-a\pmod{(T-a)^J}$ since $J<p$. Substituting $Z=a-T$ in the truncated series gives $\prod_i(a-u_i)^{-t}=1$ modulo $(T-a)^J$ by the clique property. The denominators are units since $A\cap B=\varnothing$.

Take $Q\in\F[T,U_1,\ldots,U_d]$ of degree $<nJ/2$ in $T$ and degree $<e$ in each $U_i$. Expand $Q\sum_{j<J}(-z)^jW_j$ in a basis of $\V(e,J)$ chosen from its generators. The coefficients lie in $\F[T]$ since the change of generators uses only constants in $\F$ (compare Laurent monomials in $\UU$). Reduce these coefficients modulo $D_A$ and call the resulting function $F$.

\newpage\noindent Require each reduced coefficient to have degree $<nJ-d(J+e)$. By the lemma this costs at most
\[
           d(J+e)\dim_K\V(e,J)\ll_d J^2e^{d-1}=o(nJe^d)
\]
linear conditions. There are at least $nJe^d/2$ unknowns, so we may take $Q\ne0$. On the grid, $F\equiv Q\pmod{D_A}$ by \eqref{local}. Multiply by $\prod_i U_i^{t+J}$. Each cleared generator has total degree at most $d(J+e)$, and the cleared $Q$ has degree at most $nJ/2+d(t+J+e)<nJ$. Thus after evaluation both sides have degree $<\deg D_A$ in $T$, so $F=Q$ on the grid. In particular $F\ne0$ by interpolation, since $Q$ has degree $<n$ in each $U_i$ over $K$.

\step{Many different pole orders.}
Evaluation intertwines $\partial=\partial_T+\sum_i\partial_{U_i}$ with ordinary $T$-differentiation. Since $\partial W_j=(j+1)W_{j+1}$, the $Je^{d-1}$ functions
\[
          U_2^{i_2}\cdots U_d^{i_d}\partial^j F,\qquad
          0\le i_2,\ldots,i_d<e,\quad 0\le j<J,
\]
belong to $\V(2e,2J)$. They are independent over $K$. Indeed every power of $U_1$ in $F$ is negative, so the pole order at $U_1=0$ lies between $1$ and $t+J-1$. It increases by one at each differentiation since $t+2J<p$. For the highest derivative in a dependence, its leading coefficient would be multiplied by a nonzero polynomial in $U_2,\ldots,U_d$.

Replacing $F$ by $Q$ on the grid gives individual degrees $<2e$ in $\UU$. The images span at most $(2e)^d=o(Je^{d-1})$ dimensions, contradicting the lemma. Finally $d/(3d-1)\to1/3$, so we may fix $d$ arbitrarily large before letting $p\to\infty$.
\end{proof}

\section*{2. Proof of the grid lemma}

\step{Normalize the coefficients.}
For $(a)_r=a(a-1)\cdots(a-r+1)$ and $0\le i\le h$,
\begin{equation}\label{bin}
             \frac{\binom{s-h}{j-i}}{\binom{s}{j}}
              =\frac{(j)_i(s-j)_{h-i}}{(s)_h}.
\end{equation}
Negative lower indices give zero. In all applications $s\sim p/2$ and $j,h=o(p)$, so the denominators are nonzero. The key point is that the right side has degree at most $h$ in $j$.

Put $x_i=U_i^{-1}$ and $s=p-t+e-1$. After removing the common factor $(x_1\cdots x_d)^{t-e+1}$, a generator $\UU^\ii W_j$ becomes
\[
 \xx^{\boldsymbol\ell}\sum_{|\al|=j}\left(\prod_{r=1}^d
                  \binom{p-t}{\alpha_r}\right)\xx^\al,\qquad \ell_r=e-1-i_r ,
\]
since $\binom{-t}{a}=\binom{p-t}{a}$ in $\F$ for $0\le a<p$. Write $c_s(\be)=\prod_r\binom{s}{\beta_r}$. On $|\be|=j+|\boldsymbol\ell|$, the coefficient of $\xx^\be$ divided by $c_s(\be)$ is, by \eqref{bin},
\[
       \prod_{r=1}^d\frac{(\beta_r)_{\ell_r}(s-\beta_r)_{e-1-\ell_r}}{(s)_{e-1}}.
\]
This has degree $<e$ in each variable. For $k=d$, $b=de$, $R=J+de$ the reduced generator lies in
\begin{equation}\label{space}
 \Lcal_k(b,R)=\left\{\sum_{|\al|<R}c_s(\al)
 f_{|\al|}(\al)\xx^\al:\ f_j\in K[z_1,\ldots,z_k],\ \deg f_j\le b\right\}.
\end{equation}
On $|\al|=j$ eliminate one coordinate. Thus $\dim_K\Lcal_k(b,R)\le R\binom{b+k-1}{k-1}\le C_k Rb^{k-1}$. This gives the dimension bound since $R\asymp J$. The common factor is nonzero on the grid.

\newpage
\step{Induction.}
Keep $s\sim p/2$ unchanged in the induction on $k$. Let $\nu_k(b,R)$ be the kernel dimension over $K$ for \eqref{space} at $x_i=(T-u_i)^{-1}$, $u_i\in B$. We claim
\begin{equation}\label{ind}
 \nu_k(b,R)=o(Rb^{k-1})\quad\text{if}\quad
 1\le b=o(n),\quad R=o(p),\quad Rb^{k-1}=o(n^k).
\end{equation}
This suffices by the choices of $b,R$ above. For $R\le n$ interpolation gives injectivity, settling $k=1$. Assume the claim for $k-1$.

\step{Many relations of bounded degree.}
Suppose that $R>n$ and $\nu_k(b,R)\ge\eta Rb^{k-1}$ along a sequence, for some fixed $\eta>0$. Choose a basis of \eqref{space} over $K$ from the generators with a single monomial in one $f_j$. It consists of polynomials over $\F$. Put $a=\dim_K\Lcal_k(b,R)$ and $D=LR$ for a fixed integer $L>2kC_k/\eta$. Allow each basis coefficient to be a polynomial in $T$ of degree at most $D$. The space of such $P(T,\xx)$ vanishing on the grid has dimension over $\F$ at least
\begin{equation}\label{height}
 (D+1)a-(a-\nu_k(b,R))(D+1+kR)\ge (\eta/2)DRb^{k-1}.
\end{equation}
Indeed the evaluation matrix has rank $a-\nu_k(b,R)$, so it suffices to impose vanishing on this many independent rows. Each row gives at most $D+1+kR$ scalar conditions after clearing denominators by $\prod_i(T-u_i)^R$. We may take $\deg_T f_j\le D$ throughout.

\step{Remove one variable.}
Set $N=\lceil100kbD/n\rceil$ and $M=4N$. Then $N\ge100kb$, $M=o(R)$ and
\[
              M b^{k-2}\ll_{k,\eta} Rb^{k-1}/n=o(n^{k-1}).
\]
This permits induction in $k-1$ variables with cutoff $M$ in place of $R$.

Filter the space in \eqref{height} by total $\xx$-degree, in steps of $N$. Of the $\lceil R/N\rceil$ steps, one increases the dimension by $\gg_{k,\eta} DNb^{k-1}$. Take a linear complement of the previous space in this one. Every nonzero $P$ in the complement has degree $q$ with $q_0-N<q\le q_0$ for a common $q_0<R$. Write $\xx=(X,\yy)$ and recall $z=T-T^p$. Form
\begin{equation}\label{lift}
          H(T,\yy)= z^{q_0}P(T,z^{-1},\yy)
                    \bmod \prod_{u\in B}(T-u)^M ,
\end{equation}
taking remainders of degree $<nM$ in $T$. We claim that $H=0$ as a polynomial for some nonzero $P$.

First, $H\in\Lcal_{k-1}(b,M)$. The factor $z^{q_0-i}$ on $X^i\yy^\be$ has exponent $\ge|\be|$, so $|\be|\ge M$ contributes zero. On $|\be|=h<M$, writing $\Pi=\prod_{u\in B}(T-u)^M$, we have
\[
 \frac{[\yy^\be]H}{c_s(\be)}
   =\operatorname{rem}_{\Pi}\sum_{i=0}^{q_0-h}\binom{s}{i}z^{q_0-i}f_{i+h}(i,\be).
\]
Taking remainders in $T$ is $\F$-linear, so each $T$-coefficient has degree at most $b$ in $\be$.

Require $\deg_T H<nM-2kM$. Each of the top $2kM$ coefficients costs at most $\dim_K\Lcal_{k-1}(b,M)$ conditions over $\F$ by the formula above. Now $H$ vanishes on the smaller grid. Indeed, substitute $y_i=(T-v_i)^{-1}$ with $v_i\in B$ and multiply by $\prod_i(T-v_i)^{2M}$. The result has degree $<nM$ and is divisible by $(T-u)^M$ for every $u\in B$. If some $v_i=u$ the clearing factor suffices since $\deg_{y_i} H<M$. Otherwise all denominators are units at $u$. Replace $z$ by $T-u$ modulo $(T-u)^M$ in \eqref{lift} after expanding in nonnegative powers of $z$, and use the grid relation for $P$.

Write $\nu'=\nu_{k-1}(b,M)$. Some $\nu'$ monomial coordinates determine any element of the kernel over $K$ by an invertible minor. Each such coordinate of $H$ lies in $\F[T]_{<nM}$, so the remaining $H$ span at most $nM\nu'$ dimensions over $\F$. By induction, the total cost of $H=0$ is at most
\[
 O_k(M^2 b^{k-2})+o(nM^2 b^{k-2})=o(DNb^{k-1}),
\]
since $nM\asymp_k bD$. This proves the claim.

Fix such a nonzero $P$. Its degree $q$ is at least $n$ by grid interpolation. For $u\in B$, put $U=T-u$. Since $z=U-U^p\equiv U\pmod{U^{4N}}$, the polynomial in \eqref{lift} gives
\begin{equation}\label{lifted}
            U^{q_0}P(T,U^{-1},\yy)\equiv0\pmod{U^{4N}}
              \quad\text{coefficientwise in }\yy .
\end{equation}
\newpage
\step{Interpolate in a coefficient index.}
Set $f_j=0$ for $j>q$ or $j<0$. Write $\yy=(Y,\mathbf w)$. Choose $i\in\{0,\ldots,b\}$ and $\be\in\{0,\ldots,b\}^{k-2}$ such that
\[
                f_q(i,q-i-|\be|,\be)\ne0.
\]
Indeed the restriction of $f_q$ to the hyperplane of coordinate sum $q$ is nonzero of degree at most $b$, so interpolation gives such a choice. Here $q-i-|\be|\ge n-(k-1)b>0$. For $k=2$ the index $\be$ is empty.

Put $q'=q-|\be|$. For $0\le j\le q'$ let
\[
 G_j(T,u)=\sum_{a=0}^{q'-j}U^a\binom{s}{q'-j-a}
                         f_{q-a}(q'-j-a,j,\be).
\]
The coefficient of $Y^j\mathbf w^\be$ in \eqref{lifted} is $\binom{s}{j}c_s(\be) U^{q_0-q+j+|\be|}G_j(T,u)$.
For $j\le\min(q',N+b)$ the exponent is at most $2N-1+(k-1)b<3N$. Thus $U^N\mid G_j(T,u)$ for these $j$.

This divisibility holds for \emph{every} $j\le q'$. Modulo $U^N$ only $0\le a<N$ matters, and terms with $a>q'-j$ are zero. Divide by $\binom{s+N}{q'-j}$. For each $a<N$, identity \eqref{bin} gives
\[
 \binom{s}{q'-j-a}\Big/\binom{s+N}{q'-j}
   =\frac{(q'-j)_a(s+N-q'+j)_{N-a}}{(s+N)_N}.
\]
The normalized sum has degree at most $N+b$ in $j$ over $\F[T]/(U^N)$. If $q'\ge N+b$, interpolate at $0,\ldots,N+b$, whose pairwise differences are units. Otherwise we are done.

\step{Count zeros.}
Take $j=q'-i$ and view $u$ as an indeterminate. Then $G=G_j(T,u)$ is nonzero since $G(T,T)=\binom{s}{i}f_q(i,q'-i,\be)\ne0$. We have
\[
       \deg_u G\le b,\qquad \deg_T G\le D+b<p,\qquad
       (T-u)^N\mid G(T,u)\quad\text{for all }u\in B.
\]
We finish with the Wronskian argument of \cite{C,GK}. Let $h_1,\ldots,h_l$ be a basis for the $\F$-span of the coefficients of $G$ in powers of $u$. Then $l\le b+1$ and $W=\det(h_j^{(i-1)}(T))_{i,j=1}^l$ is nonzero. Indeed, taking a basis of distinct degrees below $p$ gives a nonzero Vandermonde determinant in the leading term. For at least $n-b$ choices of $u\in B$, the polynomial $G(T,u)$ is nonzero. Use it as the first basis vector, changing $W$ only by a nonzero scalar. Its column is divisible by $(T-u)^{N-l+1}$. Consequently
\[
                    (n-b)(N-b)\le\deg W\le(b+1)(D+b).
\]
Since $N\ge100kbD/n$, $b=o(n)$ and $D\ge n$, this is impossible. The grid lemma follows. \hfill$\square$

\section*{3. An explicit error term}

\noindent We now let the dimension grow with $p$. Each step of the induction can cost a constant fraction of the kernel dimension relative to its natural scale. We use Brunn--Minkowski on leading exponents to recover this loss before the next step.

\begin{theorem}
For all sufficiently large primes $p\equiv1\pmod4$,
\[
                 \omega(G_p)\le p^{1/3}\exp\big((\log p)^{1/3}\big),
\]
where $\log$ denotes the natural logarithm.
\end{theorem}

\noindent\emph{Proof.} Suppose the bound fails along a sequence of primes. Put
\[
 L=(\log p)^{1/3},\quad d=\lfloor L^2/3\rfloor,\quad
 n=\lfloor p^{1/3}\exp(L)/2\rfloor,\quad
 \theta=\exp(-L),\quad \Lambda=\lceil d^4/\theta\rceil .
\]
Take disjoint sets $A,B$ of size $n$ in a clique violating the bound. All error terms below are uniform over the at most $d-1$ steps of the argument.

\step{Keep separate degree bounds.}
Let $\mathcal P_k(E,R)$ be the space in \eqref{space} with cutoff $R+kE$ in place of $R$, parameter $s=s_E=p-t+E-1$, and $\deg_{z_i}f_j<E$ for every $i$. Write $\mu_k(E,R)$ for its kernel dimension over $K$ on the same grid. On each layer $|\al|=j$, the multiples of $\sum z_i-j$ by polynomials of individual degrees $<E-1$ vanish. Consequently
\begin{equation}\label{separate}
 \dim_K\mathcal P_k(E,R)\le (R+kE)(E^k-(E-1)^k)\le k(R+kE)E^{k-1}.
\end{equation}
As in Section 2, dividing by $(x_1\cdots x_k)^{t-E+1}$ embeds the $k$-variable space $\V(E,R)$ into $\mathcal P_k(E,R)$ without changing which elements vanish on the grid.

\step{Start with a large kernel.}
Use Section 1 with
\[
 J=\lceil d^2p/n\rceil,\quad e=\lceil d^3J/n\rceil,\qquad E_0=2de,\quad R_0=2J .
\]
Then $\log(E_0/n)=-3L+O(\log L)$, $J=p^{2/3+o(1)}$ and $e=p^{1/3+o(1)}$. The construction of $F=Q$ on the grid still works. Indeed $d(t+J+e)=o(nJ)$, and by \eqref{separate} the cost is $O(d^2J^2 e^{d-1})=o(nJe^d)$. In the pole argument allow each multiplier exponent to run from $0$ to $E_0-e$. The functions then lie in $\V(E_0,R_0)$, and their evaluations span at most $E_0^d$ dimensions. Thus
\[
 \mu_d(E_0,R_0)\ge J(E_0-e)^{d-1}-E_0^d\ge\theta R_0 E_0^{d-1},
\]
since $(1-1/(2d))^{d-1}\ge1/2$ and $E_0=o(J)$.

\step{One step of descent.}
Suppose $2\le k\le d$, $E_0\le E\le n\exp(-5L/4)$, $R\le R_0$ and
$\mu_k(E,R)\ge\theta R E^{k-1}$. Then $R+kE>n$ by interpolation, so $R\ge(1-o(1))n$. Put
\[
 D=\Lambda R,\quad w=\lceil ED/n\rceil,\quad M=12w,\quad N=3w.
\]
Here $D=o(p)$, $w\sim ED/n$, $w=o(R)$ and $d^2 E=o(w)$. We claim
\begin{equation}\label{descending}
                  \mu_{k-1}(E,M)\ge(\theta/64)M E^{k-2}.
\end{equation}

Repeat \eqref{height}, clearing by $\prod_i(T-u_i)^{R+kE}$. The error in the dimension count is at most $k(R+kE)\dim_K\mathcal P_k(E,R)=O(d^2R^2E^{k-1})$, negligible compared with $\theta D R E^{k-1}$ since $\theta\Lambda\ge d^4$. Thus we have at least $(1-o(1))\theta D R E^{k-1}$ dimensions. Filter the $R+kE$ possible degrees in blocks of length $4w$. Some block gives a subspace of dimension at least $(4-o(1))\theta D w E^{k-1}$ with $q_0-4w<q\le q_0$ for each nonzero member.

Form $H$ as in \eqref{lift}. The same coefficient formula preserves the separate degree bounds, and $\deg_{\yy}H<M$. If \eqref{descending} fails, our two costs for forcing $H=0$ are together at most
\[
 2kM\dim_K\mathcal P_{k-1}(E,M)+nM\mu_{k-1}(E,M)
 \le (144/64+o(1))\theta D w E^{k-1}.
\]
Indeed $nM^2\sim144EDw$, the first cost is $O(d^2M^2E^{k-2})$ and $d^2/(\theta n)=o(1)$. Since $144/64<4$, we get \eqref{lifted} for a nonzero $P$.

Now $f_q(i,q-i-|\be|,\be)$ has degree at most $2E-2$ in each free variable, so we can take $i$ and all components of $\be$ at most $2E-2$. In the coefficient argument of Section 2, $f_{q-a}(q'-j-a,j,\be)$ also has degree at most $2E-2$ in $j$. For $j\le \min(q',N+2E)$, the initial exponent of $U$ is at most $4w+N+2kE<3N$. Interpolating if $q'>N+2E$ gives $U^N\mid G_j$ for all $j\le q'$. The Wronskian gives the contradiction
\[
 (3-o(1))ED\le (n-2E)(N-2E)\le 2E(D+2E)=(2+o(1))ED.
\]

\step{Recover the lost factor.}
Write $m=k-1$, $\lambda=5/L$, $h=\lceil\lambda E\rceil$, $r=\lceil\lambda M\rceil$. We show that
\begin{equation}\label{recover}
                    \mu_m(E+h,M+r)\ge\theta(M+r)(E+h)^{m-1}.
\end{equation}
On $\mathcal P_m(E,M)$ use the operator
\[
 \mathcal D=-\partial_T+\sum_{i=1}^m(x_i^2\partial_{x_i}-s_E x_i).
\]
Its differential part acts as $-d/dT$ after evaluation, so $\mathcal D$ preserves grid vanishing. It raises the cutoff by one. Apart from $-\partial_T f_j$, the new normalized coefficient on layer $j$ is
\[
 -\sum_i\alpha_i f_{j-1}(\al-\mathbf e_i)
 =-j f_{j-1}(\al)+\sum_i\alpha_i\big(f_{j-1}(\al)-f_{j-1}(\al-\mathbf e_i)\big).
\]
Here $\mathbf e_i$ is a unit vector and $f_j=0$ outside the original range. The difference lowers the degree in the $i$th variable, so the separate bounds persist. In lexicographic order a leading exponent $\al$ becomes $\al+\mathbf e_1$ since $\alpha_1-s_E\ne0$ throughout the $r$ iterations, by $M+r+mE=o(p)$.

By row reduction choose a kernel basis with distinct leading exponents forming a set $S$. Apply $\mathcal D$ zero through $r$ times, then multiply by $\xx^{\mathbf a}$ with $a_1=0$ and $0\le a_i\le h$ for $i>1$. The new normalized coefficient on layer $j$ is $f_{j-|\mathbf a|}(\be-\mathbf a)$ times $\prod_i\big[\binom{s_E}{\beta_i-a_i}/\binom{s_E+h}{\beta_i}\big]$, a factor of degree at most $h$ in each variable by \eqref{bin}. Here $f$ denotes the layers just before multiplication. The cutoff increases by $r+mh$, so all results lie in the enlarged kernel.

Its dimension is at least $|S+I|$ by distinct leading exponents, where $I$ consists of the lattice points of $[0,r]\times[0,h]^{m-1}$. Brunn--Minkowski for $S+[0,1]^m$ and this box gives
\[
 |S+I|^{1/m}\ge |S|^{1/m}+(rh^{m-1})^{1/m}.
\]
Indeed the sum is $(S+I)+[0,1]^m$. By \eqref{descending}, $|S|\ge\delta M E^{m-1}$ with $\delta=\theta/64$. Dividing by the new scale and using weighted AM--GM gives
\[
 \frac{|S+I|}{(M+r)(E+h)^{m-1}}
 \ge (1-o(1))\left(\frac{\delta^{1/m}+\lambda}{1+\lambda}\right)^m
 \ge (1-o(1))\delta^{1/(1+\lambda)}>\theta,
\]
since rounding costs at most $\exp(1/M+d/E)=1+o(1)$ and $\delta^{1/(1+\lambda)}/\theta\to\exp(5)/64>1$.

\step{Iterate.}
For $0\le i<d-1$, take $k=d-i$ and set $(E_{i+1},R_{i+1})=(E_i+h,M+r)$ as above. Uniformly over these steps,
\[
 \log(E_i/n)\le -3L+5i/L+O(\log L),\qquad
 \log(R_{i+1}/R_i)\le -2L+5i/L+O(\log L).
\]
These follow from $E_{i+1}/E_i\le1+5/L+1/E_0$ and $M\sim 12\Lambda E_iR_i/n$. Thus $E_i\le n\exp(-5L/4)$ even at $i=d-1$, and the $R_i$ decrease, verifying the hypotheses at each step. Summing gives
\[
 \log(R_{d-1}/n)\le L^3/3-2L(d-1)+5(d-1)(d-2)/(2L)+O(d\log L)
             =(-1/18+o(1))L^3.
\]
Thus $R_{d-1}+E_{d-1}<n$, whereas \eqref{recover} gives a nonzero kernel in one variable. This contradicts interpolation. \hfill$\square$

\step{Directions.}
For disjoint $A,B$ of size $n$, fix $b_0\in B$. We still get $n\ll_d p^{d/(3d-1)}$ if all slopes from $(a,a)$ to $(b_0,b)$ are squares. Indeed the quadratic character is then constant on each $a-B$. Keep the majority sign, trim to equal sizes and dilate by a nonsquare if necessary. Di Benedetto, Solymosi and White \cite{DSW} obtained the square-root bound by counting directions of the full grid.

\step{AI assistance.}
ChatGPT (OpenAI) was used to develop the proof and draft this note.

\begingroup\small\raggedright
\renewcommand{\refname}
\endgroup
\end{document}